\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue!45!black}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\La}{\Lambda}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ass}{\operatorname{Ass}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rk}{\operatorname{rank}}
\title{Exact Periodic Class-Number Formulas in Two-Variable Iwasawa Towers}
\author{Requirebuzz}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give an exact eventual formula for the valuations of ordinary class numbers in arbitrary two-variable number-field Iwasawa towers, including at two. The formula is a linear combination of $p^{2n}$, $np^n$, $p^n$ and $n$, plus a periodic function. The periodic contribution is controlled by the residue degrees of normalized one-dimensional branches of the unramified Iwasawa module in characteristic $p$. The argument also applies to the torsion in the coinvariants of any finitely generated torsion two-variable Iwasawa module, even when the coinvariants have positive rank.
\end{abstract}

\section{Statements}
Fix a prime $p$, a group $\Gamma\simeq\Z_p^2$ with basis $\gamma_1,\gamma_2$, and $\La=\Z_p[[\Gamma]]$. Write $q=p^n$, $u_{i,n}=\gamma_i^q-1$, $I_n=(u_{1,n},u_{2,n})$, $R_n=\La/I_n$ and $N_n=N/I_nN$ for a $\La$-module $N$. For a finite type $\Z_p$-module $W$, write $t(W)$ for the length of its torsion and $\overline W=W/W_{\rm tors}$.
\begin{thm}\label{module}
If $M$ is finitely generated and torsion over $\La$, for all sufficiently large $n$
\[
 t(M_n)=a q^2+b n q+c q+d n+\eta(n),
\]
where the coefficients are rational and $\eta$ is periodic. A period is
\[
 L(M)=\mathop{\mathrm{lcm}}_{\substack{P\in\Ass_{\La}M\\\mathrm{ht}\,P=2,\ p\in P}}[k_P:\F_p],
\]
where $k_P$ is the residue field of the normalization of $\La/P$ and the empty least common multiple is one. In particular the periodic term is constant if $M[p]$ is finite, or if all the displayed residue fields are $\F_p$.
\end{thm}
\begin{thm}\label{arith}
For any number-field $\Z_p^2$-extension $K_\infty/K$, write $K_n=K_\infty^{\Gamma^{p^n}}$. For all sufficiently large $n$,
\[
 v_p(h(K_n))=\mu q^2+\ell_0nq+cq+dn+\eta(n).
\]
Here $\mu,\ell_0$ are the Cuoco--Monsky coefficients; a period for $\eta$ is $L(X)$ for the ordinary unramified module $X$. At $p=2$ we impose complete splitting at the real places when defining the ordinary unramified extension.
\end{thm}
This gives a replacement formula for the polynomial shape in Greenberg's class-number conjecture, stated as Conjecture 1.1 in \href{https://webapps.math.uci.edu/~dwan/greenberg.pdf}{Wan}. It does not assert a constant remainder. The author's separate odd-prime realization paper supplies examples with nonconstant remainders, not an input here.

\section{One-dimensional branches}
\begin{lem}\label{branches}
For a finite type $\La$-module $U$ of dimension at most one, eventually
\[
 t(U_n)=\alpha q+\beta n+\eta_U(n)
\]
with period dividing $L(U)$. The quotient maps on $\overline{U_n}$ are eventually isomorphisms.
\end{lem}
\begin{proof}
A finite submodule $T$ embeds in $U_n$ for large $n$: $I_n$ eventually lies in any fixed power of the maximal ideal, and Krull intersection together with finiteness of $T$ applies. Removing the largest finite submodule therefore changes the length by an additive constant. The remaining $U$ embeds in the sum of its height-two localizations with images $U(P)$ in each. It has finite index in $\bigoplus_P U(P)$: localization at every height-two support prime gives an isomorphism, and the kernel before removing $T$ and the cokernel have finite length.

On a horizontal branch ($p\notin P$), $U(P)$ is finite free over $\Z_p$, since it has no $p$-torsion and its reduction modulo $p$ is finite. It is complete as a finite module over the complete local ring; the induced $p$-adic topology is the same since the reduction is finite. Use $L_P=U(P)$. For a fixed sufficiently large $e$, $\gamma_i^{p^e}$ lies in $1+p^2\operatorname{End}(L_P)$. Put $D_i=\log(\gamma_i^{p^e})$. Then $u_{i,n}=p^{n-e}D_i C_{i,n}$ with invertible $C_{i,n}\to1$, by the exponential series. Thus the sum of images is $p^{n-e}(D_1 L_P+D_2 L_P)$. Its quotient has affine torsion length and a fixed torsion-free quotient. The kernel of the row of the two operators differs from the fixed row kernel by diagonal operators tending to the identity.

On a vertical branch take $a$ with $P^a U_P=0$, let $A=(\La/P^a)_P$, and let $A_0$ be the image of $\La/P^a$. The normalization of the complete one-dimensional domain $\La/P$ is the single finite complete DVR $k[[z]]$, where $k=k_P$. The finite étale coefficient ring $W(k)$ lifts through the nilpotent ideal of $A$. Choose a lift $\tau$ of $z$ in $A$, and set $B=A_0[W(k),\tau]$. This is finite over $A_0$: a lifted integral relation for $\tau$ is nilpotent and can be raised to a power. Its reduction is the full $k[[z]]$, since it contains both $k$ and $z$ and is closed in the finite normalization. It is complete local and finite over $S=W_a(k)[[z]]$ via $z\mapsto\tau$. Indeed its quotient by $\tau$ is finite, and it is complete for the $\tau$-adic topology. Moreover $B[1/\tau]=A$ because the localized reduction is a field and all elements outside $P$ become units; $B/A_0$ has finite length. The ring $S[1/z]$ is Artinian principal local with ideals generated by powers of $p$. Its elementary divisor theorem expresses $U_P$ as a sum of $W_{a_j}(k)[[z]][1/z]$. An appropriate fixed negative power of $z$ times the standard lattice gives $L_P$ containing $BU(P)$ with finite index. The lattices contain fixed $z$-power multiples of each other by finite generation. Thus $U$ is an open subgroup of $L=\bigoplus_P L_P$, without asserting $\La$-stability of $L$. For example a fixed maximal-ideal power annihilates the finite cokernel inside the sum of branch modules; on vertical branches it contains a sufficiently deep $z$-power lattice, since the closed fibre of the finite extension $A_0\to B$ is zero dimensional.

Let $\xi_i$ in $zW_a(k)[[z]]$ lift the reduction of $\gamma_i-1$, and let $\sigma$ combine Witt Frobenius with $z\mapsto z^p$. For a sufficiently large fixed $e$, on $U_P$ the operator $u_{i,n}$ is scalar multiplication by $\sigma^{n-e}(f_i)$, with $f_i=(1+\xi_i)^{p^e}-1$. Indeed changing a lift by an element of the nilpotent maximal ideal in $A$ makes no difference after sufficiently many $p$-powers: if the ratio is $1+t$ with $t$ in its $j$th power, taking a $p$-power puts the difference in its $(j+1)$st power. In $S$, $x^p$ and $\sigma(x)$ are congruent modulo $p$, and their $p^{a-1}$th powers coincide. Iterating gives the displayed formula. At least one $\xi_i$ reduces to a nonzero element modulo $p$, since otherwise the support prime would be maximal. Each branch row has finite cokernel. Pullback by the finite free map $\sigma$ multiplies its $\Z_p$-length by $p$, as is seen on the residue field, and it preserves the row kernel by flatness. Modulo any fixed $z^b$, the pullback of a fixed finite list of kernel generators eventually sees only the Witt-Frobenius conjugates of their constant terms. Hence the kernel image at that precision is periodic of period dividing $[k:\F_p]$.

For large $n$ the two operators preserve $L$ and their summed image $I_nL$ is inside $U$. For the row map $W_n:L^2\to L$,
\[
 I_nL/I_nU\simeq L^2/(U^2+\ker W_n),\qquad
 0\to I_nL/I_nU\to U_n\to L/I_nL\to L/U\to0.
\]
These are statements of additive groups, so they do not require the comparison lattice to be $\La$-stable. The first finite length is periodic by the fixed-precision kernel calculation, even if $U$ imposes congruences between branches. The image of $U$ in the free quotient of $L/I_nL$ is a fixed horizontal lattice; all the other images are in the torsion. This proves both the asserted length formula and stability under transition maps.
\end{proof}

\section{Resolving the module and stratifying finite characters}
Remove the finite submodule as in Lemma~\ref{branches}. The remaining module has depth at least one over the regular local ring of dimension three, so choose a free resolution in degrees zero through two. Write its dual as $F_0^*\xrightarrow{A}F_1^*\xrightarrow{B}F_2^*$, and put $E=\coker B$. Let $H_n^i$ be its cohomology after reduction to $R_n$. The coefficient of the identity in the group-algebra product gives a perfect integral pairing on $R_n$. Universal coefficients for the resulting $\Z_p$-dual complex give
\[
 H_n^0=\operatorname{Hom}_{\Z_p}(M_n,\Z_p),\qquad t(H_n^1)=t(M_n),\qquad H_n^2=E_n.
\]
The module $E=\operatorname{Ext}^2_{\La}(M,\La)$ has dimension at most one, since it vanishes at height one.

We use two results of Monsky on finite-order characters. A nonzero power series in two variables has zero set a finite union of flats (here lines and points). One may also start with a finite covering by such flats and restrict to each line, where a nonzero one-variable series has only finitely many zeros among the finite-order characters. A line is $\chi(h)=\zeta$ with $h$ primitive and $\zeta$ of $p$-power order. On the complement of finitely many flats, the sum of valuations of a nonvanishing power series over characters of exponent dividing $q$ is eventually in
\[
 \mathcal Y_2=\operatorname{span}_{\Q}\{q^2,nq,q,n,1\}.
\]
For a line the corresponding span is $\{q,n,1\}$. The exact valuation-sum result for semialgebraic sets is restated in Proposition~3.9 of \href{https://doi.org/10.1112/jlms.70183}{Tateno--Ueki}. These statements also apply to ratios by subtraction. On a line the finite coefficient field can be handled by taking the product of conjugate power series to return to $\Z_p$ coefficients, after adjoining to the omitted finite set all of its Galois conjugates. The omitted extra evaluations eventually contribute only constants. Sum invariant valuations and divide by the coefficient field degree. Conjugate lines are grouped using $s=\Phi_{p^j}(h)$, with $s=h-1$ if $j=0$; their integral quotient is $\Z_p[\zeta_{p^j}][[T]]$ in a complementary coordinate. All exceptional intersections, rank drops and zeros of the required minors on each line are put into a finite exceptional set.

\section{Recovering the cohomology lattices}
Form $D_0,D_1$ as finite sums of line modules $\La/(s)$ and point modules $\Z_p[\chi(\Gamma)]$. For large $n$ their coinvariants are $\Z_p$-free: a line gives $\Z_p[\zeta][\Z/q]$ and a point gives a fixed module. Choose maps
\[
 \psi_0:M\longrightarrow D_0,\qquad \psi_1:F_1^*\longrightarrow D_1,\quad \psi_1 A=0 .
\]
We require injectivity at every finite character on the specialized $M$ and on $\ker B_\chi/\im A_\chi$, respectively, and isomorphism away from the finite exceptional set. For each line take coordinates over its fraction field and clear denominators. Cohomology here is taken \emph{after} specializing the two matrices to the line. The linear forms on the cohomology quotient lift to forms on the full middle term annihilating the image of $A$. These remain valid after clearing denominators since the line ring is a domain. The ranks and chosen coordinates can fail at only finitely many torsion points on that line. Choose and clear denominators in a full coordinate system for each exceptional orbit of points, retaining any redundant coordinates from the lines. Then define
\[
 E_0=\coker\psi_0,\qquad
 E'=\coker\big(F_1^*\xrightarrow{(B,\psi_1)}F_2^*\oplus D_1\big).
\]
They have dimension at most one. At height one $B$ is split surjective, and on a line the specialization of its kernel maps onto the coordinates of $D_1$ at the generic point; Nakayama gives generation there. The construction gives the analogous assertion for $\psi_0$. At heights one not supporting a line, the point and line modules vanish.

The lattice $\overline{M_n}$ embeds in $D_{0,n}$ with saturation-index length $t(E_{0,n})$. The image of $\overline{H_n^1}$ in $D_{1,n}$ has quotient
\[
 D_{1,n}/\im H_n^1=K_n',\qquad K_n'=\ker(E'_n\to E_n),
\]
since the class of $(0,z)$ vanishes precisely when it has a preimage under $(B,\psi_1)$ with $B$-coordinate zero. Let $J_n$ be the kernel of the induced map of the free quotients, and $J_n'$ the image of $K_n'$ there. Both are eventually fixed: for $J_n$ this follows from Lemma~\ref{branches} and functoriality, and $J_n'$ is the image of the fixed module $D_1$ in the stabilized free quotient of $E'_n$. The finite quotient $J_n/J_n'$ is the cokernel of the induced map on torsion. The exact sequences on torsion and free parts give the second saturation index:
\[
 t(K_n')=t(E'_n)-t(E_n)+\operatorname{length}(J_n/J_n')=t(E'_n)-t(E_n)+c_*.
\]

\section{Volumes and the period}
Use Fourier coordinates, and define the volume valuation of a lattice in its rational span by taking the determinant of an integral basis in chosen coordinates, normalized by $v_p(p)=1$. Denote the standard coordinate volumes of the $D_{i,n}$ by $V(D_i,n)$. A line copy contributes
\[
 q c_s+[\Q_p(\zeta_{p^j}):\Q_p]\,nq/2 .
\]
Indeed its evaluation matrix is the tensor product of the coefficient embedding matrix and the size-$q$ Fourier matrix, whose square is $q$ times a permutation. Point copies contribute constants. For the rational images of the embeddings in $D_{i,n}$ choose fixed coordinates at the exceptional points. The volume valuation of the saturated image differs from $V(D_i,n)$ by a constant: the rational complementary quotient is supported on fixed exceptional characters and the image of $D_{i,n}$ in it is the evaluation image of $D_i$ itself. One may thus pass from its saturated lattice basis to a full one by lifting a basis of a fixed quotient lattice.

Use the corresponding image coordinates on the rational $M_n$ and $H_n^1$, their dual on $H_n^0$, and fixed exceptional coordinates on $H_n^2$. Put $h_0=\rk_{\Z_p}\overline{M_n}$, eventually affine in $q$, and let $v_i$ be the volume valuations of the free cohomology lattices. The integral pairing on $R_n$ is $q^{-2}\sum_\chi x_\chi y_\chi$ in Fourier coordinates. This gives
\[
 \begin{aligned}
 v_0&=2nh_0-V(D_0,n)-t(E_{0,n})+c_0,\\
 v_1&=V(D_1,n)+t(E'_n)-t(E_n)+c_1,\qquad v_2=c_2.
 \end{aligned}
\]
The last equality uses stabilization for $E_n$ and evaluation at the same finite exceptional characters.

At each character, choose bases for the boundaries, representatives of the fixed cohomology bases, and lifts of a basis of the next boundaries. Write $\Delta_n$ for the summed alternating determinant valuation of these bases relative to the original free-module coordinates. Boundary choices cancel in adjacent degrees. Gaussian elimination shows that on the generic plane the relevant determinants are ratios of fixed series on the complement of finitely many flats. On each exceptional line solve afresh over its fraction field, with the cohomology coordinates above; the new exclusions on that line are only finitely many points. The contribution of the remaining exceptional characters stabilizes. The valuation-sum theorem therefore gives $\Delta_n\in\mathcal Y_2$ eventually.

If one instead uses integral boundary bases and bases for the free cohomology quotients, the degree-$i$ determinant has valuation $t(H_n^i)$, the index in the saturated cycles. The Fourier-basis conversion on the original complexes cancels by $\sum_i(-1)^i\rk_\La F_i=0$. Comparing these choices proves
\[
 -t(M_n)+t(E_n)=\Delta_n+v_0-v_1+v_2 .
\]
Equivalently,
\begin{equation}\label{identity}
 t(M_n)=-\Delta_n-2nh_0+V(D_0,n)+V(D_1,n)
                  +t(E_{0,n})+t(E'_n)+c'.
\end{equation}
The term $t(E_n)$ cancels, including its potential periodic part in the intermediate calculation.

The only possible vertical height-two branches of a line module have residue field $\F_p$, because the reduction of $\Phi_{p^j}(h)$ is a power of $h-1$. Point modules have no such branches. The module $E_0$ is a quotient of $D_0$ and the kernel of $E'\to E$ is a quotient of $D_1$. All height-two source branches in $p$ other than these residue-degree-one branches must therefore come from $E$. At a height-two prime $P$, $E_P\ne0$ if and only if $P\in\Ass_\La M$: the localized ring is regular of dimension two, and nonvanishing of the highest Ext is equivalent to depth zero by a minimal free resolution. Lemma~\ref{branches} and \eqref{identity} prove Theorem~\ref{module}.

\section{Ordinary class groups through a fixed module}
Let $\mathcal H/K_\infty$ be the maximal unramified abelian pro-$p$ extension, with real places split. Set $X=\Gal(\mathcal H/K_\infty)$, $G=\Gal(\mathcal H/K)$ and $G(n)=\Gal(\mathcal H/K_n)$. For finite primes, inertia in $G$ injects into $\Gamma$ with image the inertia for $K_\infty/K$; only primes above $p$ can ramify, since the other finite-prime inertia in an abelian pro-$p$ extension is finite. Real inertia is trivial. Use closed augmentation ideals $\mathcal I$ in completed group rings. Continuous homology of the augmentation sequence yields
\[
 Y=\mathcal I_G/\mathcal I_X\mathcal I_G,\qquad
 0\to X\to Y\to\mathcal I_\Gamma\to0,\qquad
 0\to G(n)^{\rm ab}\to Y_n\to\mathcal I_{\Gamma/\Gamma^q}\to0 .
\]
Here the regular module is free over each subgroup in question, so its higher homology vanishes; the boundary sends a class to $g-1$. For the second sequence $Y_n=\mathcal I_G/\mathcal I_{G(n)}\mathcal I_G$. The group $G$ is topologically finitely generated by finiteness of cyclic $p$-extensions unramified outside the fixed finite set and the pro-$p$ Frattini theorem. In particular $Y$ is finitely generated over $\La$.

For each ramified prime choose an inertia group above it and a basis mapped into Smith normal form in $\Gamma$. Write the resulting list as $s_j\mapsto b_j=h_j^{p^{e_j}}$, with $h_j$ primitive and with the $h_j$ within each inertia group extendible together to a basis. Set $y_j=[s_j-1]\in Y$ and
\[
 Z=(Y\oplus\textstyle\bigoplus_j \La z_j)/
       \langle y_j-(b_j-1)z_j\rangle .
\]
There is at least one inertia generator since a wholly unramified abelian tower over a number field is impossible. The map $Y\to\mathcal I_\Gamma\subset\La$ and $z_j\mapsto1$ give a split surjection $Z\to\La$, with kernel $M$. Since $b_j-1$ is a nonzero divisor, $Y$ injects into $Z$, with quotient $\bigoplus_j\La/(b_j-1)$, and $M/X$ embeds into that quotient.

For $n\geq\max_j e_j$, the annihilator of $b_j-1$ in $R_n$ is generated by $N_{j,n}=\sum_{k=0}^{p^{n-e_j}-1}b_j^k$, by constant coefficients on each orbit. Reduction gives
\[
 0\to Y_n/\textstyle\sum_j R_nN_{j,n}y_j\to Z_n
    \to\textstyle\bigoplus_j R_n/(b_j-1)\to0 .
\]
The right-hand side is free over $\Z_p$. The terms $N_{j,n}y_j$ are $s_j^{p^{n-e_j}}-1$. Smith coordinates show that these powers are the full generators of inertia intersected with $G(n)$, and the $R_n$ action includes all conjugate primes. Quotienting $G(n)^{\rm ab}$ by these inertia images gives exactly $\operatorname{Cl}(K_n)[p^\infty]$, by ordinary class field theory: its class field composed with $K_\infty$ lies in $\mathcal H$, and conversely removing inertia makes the induced abelian extension unramified. Since $\mathcal I_{\Gamma/\Gamma^q}$ and the displayed right-hand quotient are free, and $Z_n=M_n\oplus R_n$, we obtain
\[
 \operatorname{Cl}(K_n)[p^\infty]\simeq (M_n)_{\rm tors}.
\]
In fact $\rk_{\Z_p}(M_n)=\sum_jp^{e_j}q-1=O(q)$; positive $\La$-rank would yield at least that generic rank at every one of the $q^2$ finite characters, impossible for large $n$. Thus $M$ is torsion. Finally $M/X$ is $\Z_p$-torsion-free, because each $\La/(b_j-1)$ is additively the completed group ring of $\Z_p$ times a finite cyclic group. Consequently the associated primes containing $p$ coincide for $M$ and $X$. Apply Theorem~\ref{module} and compare leading coefficients with Cuoco--Monsky (as in Monsky, Theorem 3.13). This proves Theorem~\ref{arith}.

\section{Checks and related results}
For $M=\La/(\gamma_1-1)$ one has $h_0=q$, $\Delta_n=-nq$ and $V(D_0,n)=V(D_1,n)=nq/2$, so \eqref{identity} gives zero. For $M=\La/(p,\gamma_1-1)$ one has $\Delta_n=0$, no free cohomology and $E'=E=M$, giving torsion length $q$. For $M=\La/(\gamma_1-1,\gamma_2-1)$ only the trivial point occurs, and $E'\simeq\La/(\gamma_1-1,\gamma_2-1)^2$. Finite reduction then contributes $2n$ in $t(E'_n)$ and cancels the volume term $2nh_0$. The accompanying finite module checks also include a periodic characteristic-three quartic example, reported in the author's separate realization paper, and a characteristic-two quadratic example. These are module computations, not computations of class numbers in constructed fields.

The valuation-sum and coefficient inputs are due to Monsky, \emph{Fine estimates for the growth of $e_n$ in $\Z_p^d$-extensions}, Adv. Stud. Pure Math. 17 (1989), 309--330, \href{https://doi.org/10.2969/aspm/01710309}{DOI}, and the semialgebraic formula as stated in Tateno--Ueki, Proposition 3.9. The torsion-zero stratification is Monsky's theorem on zeros of $p$-adic power series at finite characters. For context and the restricted number-field case of Kleine, see Tateno--Ueki, Remark 10.11. The refinement here separates the linear and periodic terms within the two-variable remainder and gives its bound from normalized branches. Fixed-power truncation formulas and previously known cases with no higher growth terms are distinct from the statement here.

\par\medskip
\noindent AI tools used: ChatGPT
\end{document}